\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,top=24.5mm,bottom=25.5mm,left=28mm,right=28mm,
            headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,53,81}
\definecolor{link}{RGB}{15,77,113}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdfauthor={Rui Hao},pdftitle={Fixed-point degrees for elementary abelian groups at odd primes},
 pdfsubject={Genuine equivariant stable homotopy theory},bookmarksnumbered=true,
 pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\TT}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Db}{\mathcal D_b}
\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cO}{\mathcal O}
\newcommand{\St}{\mathrm{St}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sm}{\wedge}
\newcommand{\sus}{\Sigma^\infty}
\newcommand{\sug}{\Sigma^\infty_G}
\newcommand{\sg}{\mathfrak S}
\newcommand{\ex}{\mathfrak d}
\newcommand{\opT}{\mathscr T}
\newcommand{\eg}{E_r^\chi}
\newcommand{\eb}{E_b^\chi}
\newcommand{\un}{\mathrm U}
\newcommand{\fun}{\operatorname{Map}}
\newcommand{\limone}{\lim\nolimits^{1}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\markdeg}{mark}
\DeclareMathOperator{\Cotor}{Cotor}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\cofib}{cofib}
\DeclareMathOperator{\hocolim}{hocolim}
\DeclareMathOperator{\holim}{holim}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\type}{type}
\ifdefined\pdfglyphtounicode
  \def\mathsizes#1#2{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mathsizes{parenleft}{0028}\mathsizes{parenright}{0029}
  \mathsizes{bracketleft}{005B}\mathsizes{bracketright}{005D}
  \mathsizes{braceleft}{007B}\mathsizes{braceright}{007D}
  \mathsizes{floorleft}{230A}\mathsizes{floorright}{230B}
  \mathsizes{ceilingleft}{2308}\mathsizes{ceilingright}{2309}
  \pdfglyphtounicode{parenlefttp}{239B}\pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}\pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{circleplusdisplay}{2A01}\pdfglyphtounicode{circlemultiplydisplay}{2A02}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{hatwider}{005E}\pdfglyphtounicode{tildewide}{007E}
  \pdfglyphtounicode{mapsto}{007C}\pdfglyphtounicode{arrowhookleft}{21AA}
  \pdfglyphtounicode{mu}{03BC}
  \pdfglyphtounicode{tfm:msbm10/C}{2102}\pdfglyphtounicode{tfm:msbm10/F}{D835 DD3D}
  \pdfglyphtounicode{tfm:msbm10/R}{211D}\pdfglyphtounicode{tfm:msbm10/Z}{2124}
\fi
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape\color{ink} Preprint\par}
\vspace{12pt}
{\LARGE\bfseries\color{ink} Fixed-point degrees for elementary abelian\\[4pt]
groups at odd primes\par}
\vspace{8pt}
{\large Rui Hao\par}
\end{center}
\vspace{4pt}
\begin{abstract}
Let \(G=C_p^r\) for an odd prime \(p\), and let \(V\) be its reduced real
regular representation. We bound the least \(p\)-adic valuation \(e_n\) of
a nonzero degree on \(G\)-geometric fixed points of a genuine \(p\)-local
stable map \(S^{nV}\to S^0\). For \(r,n\ge1\) the bound is
\[
 1+\floor{\frac n2}\ \le\ e_n\ \le\
 \floor{\frac{n+p^r-2+(p^r-1)/(p-1)}{2}} .
\]
The proof constructs maps using a quadratically twisted Steinberg summand
of a space of complete unitary frames. Freeness over finite Steenrod
subalgebras controls all proper fixed points. One Adams tower then
handles the successive extensions in the isotropy filtration. A dimension
estimate for one obstruction group gives the floor in the upper bound.
We compute ordinary and first derived inverse limits of the mapping
groups before and after levelwise completion. A separate comparison derives the bounded-error asymptotic
from a periodicity theorem of Burklund, Hausmann, Levy and Meier and
finite spectra of Barthel and collaborators.
\end{abstract}

\section[The degree problem]{The degree problem and the bounds}\label{sec:intro}
Fix an odd prime \(p\) and a finite rank \(r\ge1\). In genuine \(p\)-local
\(G\)-spectra on a complete universe, use derived functors and write
\begin{equation}\label{eq:data}
 \begin{gathered}
 k=\F_p,\qquad R=\Z_{(p)},\qquad G=(k^r,+),\qquad V=\R[G]-1,\\
 P=p^r,\qquad D=P-1,\qquad q=p-1,\qquad m=q/2,\qquad L=D/q .
 \end{gathered}
\end{equation}
Here \(1\) denotes the summand of constant vectors. For a real
representation \(W\) write \(a_W:S^0\to S^W\) for the zero section into
the one-point compactification. Use the same notation after stabilization.
The inverse system and its degree ideals are
\begin{equation}\label{eq:tower}
 \begin{aligned}
  M_n&=[S^{nV},S^0]^G, &
  M_n&\longrightarrow M_{n-1},\quad f\longmapsto f(1\sm a_V),\\
  I_n&=\im\big(\deg\Phi^G:M_n\longrightarrow R\big),&
  I_n&=p^{e_n(p,r)}R .
 \end{aligned}
\end{equation}
Indeed \(V^G=0\), so the target of the degree homomorphism is the
ordinary zeroth stem. The bonding maps preserve degree. Nonvanishing of
every ideal follows both from the construction below and from rational
equivariant stable homotopy theory.

\begin{theorem}\label{thm:bound}
For every odd prime \(p\) and finite rank \(r\ge1\), \(e_0(p,r)=0\). For \(n\ge1\),
\begin{equation}\label{eq:bound}
 1+\floor{\frac n2}\ \le\ e_n(p,r)\
 \le\ \floor{\frac{n+P-2+L}{2}} .
\end{equation}
For \(r=1\) equality holds on the left. In particular
\(e_n(p,r)=n/2+O_{p,r}(1)\) and \(e_n(p,r)/n\to 1/2\) for fixed \(p,r\).
\end{theorem}

The upper bound gives a degree in every layer of \eqref{eq:tower}.
At \(p=3\) it reads \(\lfloor(2n+3^{r+1}-5)/4\rfloor\).
The additive error depends on \(p,r\). We do not determine the best
constant in general.

\begin{theorem}\label{thm:limits}
For an odd prime \(p\) and \(1\le r<\infty\), let
\(\widehat M_n=\Z_p\otimes_R M_n\) in \eqref{eq:tower}. Then
\[
 \begin{array}{ll}
 \displaystyle\lim_n M_n=0,&
 \displaystyle\limone_n M_n\cong\Z_p/\Z_{(p)},\\[3pt]
 \displaystyle\lim_n\widehat M_n=0,&
 \displaystyle\limone_n\widehat M_n=0 .
 \end{array}
\]
The tower of kernels of the top degree is pro-zero.
\end{theorem}

\subsection{Relation to earlier work}
Iriye's odd-prime \(C_p\) formula \cite[Theorem, p.~159]{Iriye} gives the
lower bound. Balderrama, Hou and Zhang \cite[\S1.1, Theorem 1.1.2 and
Example 1.1.4]{BHZ} reprove it and compute simultaneous degrees for
sums of faithful complex characters of cyclic \(p\)-groups, with separate
\(2\)-primary cases. For \(C_2\), Landweber proved Bredon's conjecture
for sums of the sign representation.

The finite spectra in \cite[Theorem 2.2]{Barthel} and the periodicity theorem in the preprint
\cite[Theorem 1.10 and Example 1.11]{BHLM} already imply the
bounded-error asymptotic, on accepting the latter theorem as stated.
Section~\ref{sec:comparison} supplies the deduction, including the
height-zero scalar and the passage to finite stages. The periodicity
preprint invokes two works listed there as forthcoming. We have not
independently verified those inputs. We claim no priority for the
slope or bounded error.

Our purpose is to give a direct construction with the explicit integer
bound \eqref{eq:bound}. It is independent of the periodicity theorem.
The construction draws on Mitchell's twisted free modules and unitary
frames \cite{Mitchell}, the Steinberg decompositions of Sankar
\cite{Sankar}, and the fixed-point geometry in \cite{Barthel}. We give
the algebra in our action conventions to make the shift, the order of
the factors of the idempotent and the Bockstein action unambiguous.

\subsection{Outline}
Section~\ref{sec:frames} constructs one genuine summand \(F\) and
describes its fixed points. Sections~\ref{sec:free}--\ref{sec:borel}
compute the modules required on the successive layers. At codimension
\(b\ge1\), put \(Q=p^b\). The first cohomology degree and the loss in
an Adams vanishing bound are respectively
\[
 \sigma_b=Q-1-b,\qquad \delta_b=2(Q-1)/q-b .
\]
Their difference is \((p-3)(Q-1)/q\), zero at the smallest odd prime.
Sections~\ref{sec:family}--\ref{sec:descent} use this balance in
\(r\) successive steps in one tower. Two elementary extension arguments
give upper bounds with constants of decreasing size.
Section~\ref{sec:floor} obtains the floor by lifting a primitive vector
through the last obstruction. Section~\ref{sec:limits} proves
Theorem~\ref{thm:limits} using the lower bound and established
comparison results.

\subsection{Cyclic quotients and the top mark}\label{sub:marks}
For \(H\le G\) of codimension \(b\), geometric fixed points retain the
genuine \(G/H\)-action. One has
\[
 V^H=\R[G/H]-1,\qquad \dim V^H=p^b-1,\qquad
 \Phi^H a_V=a_{V^H}.
\]
These identifications compose along flags. As real representations,
\[
 V\cong\bigoplus_{[G:H]=p}(\R[G/H]-1).
\]
For each kernel this uses all \(m\) conjugate pairs of nontrivial
characters of the quotient. Only at \(p=3\) is there one pair per
kernel. For a hyperplane \(H\) and \(n\ge1\), \(nV^H\) is the underlying
real representation of a sum of \(nm\) faithful complex characters.
Its cyclic degree ideal has exponent \(1+\lfloor nm/q\rfloor\) by
Iriye \cite[Theorem, p.~159]{Iriye}, also \cite[Example 1.1.4]{BHZ}.
Transitivity of geometric fixed points proves the lower bound and gives
equality in rank one. At \(n=0\) the identity gives \(I_0=R\).

We record the return to \(M_0=A(G)_{(p)}\), the local Burnside ring.
Use marks as in \cite[\S2.2]{BHZ}. Write \(b_H=\codim H\) and put
\begin{equation}\label{eq:theta}
 \Theta_r=\sum_{H\le G}(-1)^{b_H}p^{(b_H-1)(b_H-2)/2}[G/H].
\end{equation}
Multiplication of each orbit coefficient by its index, followed by the
Gaussian binomial identity, gives
\[
 \markdeg_J(\Theta_r)=p\sum_{H\supseteq J}(-1)^{b_H}p^{\binom{b_H}{2}}
       =p\prod_{i=0}^{b_J-1}(1-p^i).
\]
Thus precisely the top mark survives, with value \(p\). Conversely the
mark at a hyperplane forces the top entry of any such mark vector to
lie in \(pR\). Injectivity of marks gives \(\Theta_r^2=p\Theta_r\).
For \(f\in M_n\), \(n>0\), all proper marks of \(fa_{nV}\) vanish since
the corresponding fixed representations have positive dimension.
Consequently
\begin{equation}\label{eq:return}
 fa_{nV}=\big(\deg\Phi^G f/p\big)\Theta_r .
\end{equation}
This identifies the return of a map once it exists. The projection to
cyclic subgroups in \cite[Theorem 2.2.13]{BHZ} misses this direction
when \(r>1\).

\section[The frame summand]{A genuine summand of the complete frame space}
\label{sec:frames}
Let \(\Delta=(k^r,+)\) be a second elementary abelian group, and let
\(K=\GL(\Delta)\). Write \(W_A=\C[A]-\C\) for the orthogonal complement
of the constants, with regular action \(\rho\) on \(W_G\) and
translations \(\tau_\delta\) on \(W_\Delta\). Form
\[
 Z=\Delta\backslash\Iso_{\C}(W_G,W_\Delta),\qquad X=\sug Z_+ ,
\]
where \(\Iso_{\C}\) denotes unitary isomorphisms. These are complete
frames with \(D\) columns. The translation action on the target is
free on the space of frames. The action of \(G\) is by
\(f\mapsto f\rho(g)^{-1}\), and \(K\) permutes the target basis
and normalizes translations. Thus \(Z\) is a compact smooth manifold
with commuting \(G\)- and \(K\)-actions. The complex domain here is
auxiliary. The spheres in \eqref{eq:tower} still use \(V\).

\subsection{Projector and actions}
Put \(K_j=\GL_j(k)\) and write \(B_j\) for its upper triangular subgroup.
Use the character \(\chi(g)=\det(g)^m\) lifted from \(\{1,-1\}\subset k\)
to \(\{1,-1\}\subset R\). Set
\begin{equation}\label{eq:steinberg}
 c_j=\prod_{i=1}^j(p^i-1),\qquad
 E_j^\chi=\frac{1}{c_j}
 \left(\sum_{a\in B_j}\chi(a)a\right)
 \left(\sum_{\pi\in\sg_j}\sgn(\pi)\chi(\pi)\pi\right).
\end{equation}
Inversion of group elements reverses the order in the left Steinberg
idempotent of \cite[Definitions 1--3]{Sankar}. Twisting by \(\chi\)
then gives \eqref{eq:steinberg}. This order acts on cohomology from the
right by pullback. The coefficient of the identity is \(1/c_j\), a local
unit. The rank of the projection on the regular module is
\(|K_j|/c_j=p^{\binom j2}\), by the rational trace and base change of
the direct summand over \(R\).

Choose a splitting in genuine \(G\)-spectra
\begin{equation}\label{eq:retract}
 X\xrightarrow{\pi_F} F\xrightarrow{\iota_F}X,\qquad
 \pi_F\iota_F=1,\qquad \iota_F\pi_F=\eg .
\end{equation}
Illman's equivariant triangulation theorem \cite{Illman} gives a finite
\(G\times K\)-CW structure after subdivision. Thus \(X\) and the retract
\(F\) are compact and dualizable. We use \(U\) for passage from a genuine
spectrum to a spectrum with its naive group action.

\subsection{Components and restrictions}
Fix \(H\le G\) and put \(h=\dim_k H,\ b=r-h,\ Q=p^b,\ E=G/H\).
A point \([f]\in Z^H\) determines a unique compensation
\[
 f\rho(g)=\tau_{\psi(g)} f\qquad(g\in H).
\]
Freeness gives the homomorphism law and faithfulness gives injectivity
of \(\psi:H\hookrightarrow\Delta\). Translations commute, so the label
is independent of the representative. The finitely many label conditions
are closed and disjoint, hence open in \(Z^H\). Postcomposition by \(K\)
is transitive on the labels.

In Fourier bases each nonzero character occurs once before restriction.
After restriction to \(H\) and \(\psi(H)\), both zero-weight spaces have
dimension \(Q-1\), and every nonzero weight has multiplicity \(Q\).
Thus all labels occur and each gives a connected component of the form
\begin{equation}\label{eq:dim}
 \begin{aligned}
 Z_H&=\Delta\backslash\big(\un(Q-1)\times\un(Q)^{p^h-1}\big),\\
 m_b=\dim_\R Z_H&=(Q-1)^2+(p^h-1)Q^2
             =(P-2)(Q-1)+D .
 \end{aligned}
\end{equation}
Here \(\un(0)\) is trivial. Along \(H\le H'\) the actual inclusion
\(Z^{H'}\hookrightarrow Z^H\) restricts the label and groups the
\(H'\)-weight blocks by their restrictions. Both rules compose along
flags and commute with \(K\). In particular \(\eg\) acts on this entire
diagram.

An element of \(E\) acts by column phases associated to any representative
in \(G\). Changing that representative changes only a translation.
Join these phases individually to \(1\) in the domain torus. The path
preserves every compensation equation and commutes with \(K\). Each
element therefore acts by a map homotopic to the identity on the
underlying spectrum of \(U\Phi^H F\). This claim is elementwise.
Section~\ref{sec:borel} treats the coherent action in Borel cohomology.

\subsection{Spherical coordinates at the top}
At \(H=G\) choose one isomorphism \(G\to\Delta\) to label the identity
component and transport its coordinates by \(K\). Then
\[
 Z^G\cong K\times\TT,\qquad
 \TT=\R^D/(\Z^D+p^{-1}A\Z^r).
\]
Here the rows of \(A\) are integer lifts of the nonzero characters of
\(\Delta\). Choose the \(r\) coordinate rows to be literal unit vectors.
The columns of \(p^{-1}A\) together with the \(D-r\) coordinate directions
outside these rows form a lattice basis. They are independent by the
chosen rows, and their integral span contains each missing unit vector
by multiplying the corresponding column by \(p\) and subtracting the
remaining entries. This constructs circle coordinates on the quotient
torus itself. A transfer from its \(P\)-sheeted cover would introduce
an unwanted factor.

The group \(K\) permutes the labels regularly and preserves the transported
coordinates. On suspension spectra the projector is a matrix over \(R\)
on the labels, tensored with the identity on the torus. Choosing a basis
of the image and kernel of this matrix over the local ring gives
\begin{equation}\label{eq:top}
 \Phi^G F\simeq\bigvee_{p^{\binom r2}}\sus\TT_+ .
\end{equation}
The stable splitting \(S^1_+\simeq S^0\vee S^1\) comes from the identity
point, the retraction and the cofiber. Its \(D\)-fold product gives
\(\binom Dt\) sphere coordinates of dimension \(t\), for \(0\le t\le D\).
Choose one label. Projection to a specified set of \(t\) circles
followed by the smash quotient is an actual based map to \(S^t\).
For \(t=0\) take the map constant at the nonbasepoint on that label.
Sending other labels to the basepoint gives \(h_t:Z^G_+\to S^t\).

The stable splitting gives a section of \(\sus h_t\) on the same label
and coordinate. No space-level section is needed. Give this section
trivial \(G\)-action and compose with the genuine suspension of
\(Z^G_+\hookrightarrow Z_+\) to obtain \(j_t:S^t\to X\). Its top geometric
fixed points recover the section. This works for every label and coordinate.

\begin{lemma}\label{lem:pair}
Let \(0\le t\le D,\ d\ge0\) be integers. If
\(t+d(Q-1)\ge m_b\) for every \(1\le b\le r\), there is a genuine pair
\begin{equation}\label{eq:pair}
 S^0\xrightarrow{\eta}Y_t=\Sigma^{-t}F
 \xrightarrow{\eps}S^{dV},\qquad \deg\Phi^G(\eps\eta)=1 .
\end{equation}
\end{lemma}
\begin{proof}
Extend \(h_t\) over the orbit cells of \(Z_+\). After subdivision a
cell of type \(G/H\) has dimension \(i\le m_b\), as its representative
lies in \(Z^H\). For \(H<G\) and \(i>0\) the boundary map has source
\(S^{i-1}\) and target \(S^{t+d(Q-1)}\). The strict inequality
\(i-1<t+d(Q-1)\) suffices, including when the two cell dimensions agree.
For a zero-cell choose a fixed point of the target. This constructs a
\(G\)-map \(\widetilde h_t:Z_+\to S^{t+dV}\) with the given restriction.
No \(K\)-equivariance is needed for this extension. Use
\[
 \eta=\Sigma^{-t}\pi_F j_t,\qquad
 \eps=c_r\Sigma^{-t}\widetilde h_t\iota_F .
\]
Only the identity carries the chosen label back to itself. Its
coefficient \(1/c_r\) in \eqref{eq:steinberg} gives the asserted degree.
\end{proof}

\subsection{Reduction to a component on cohomology}\label{sub:component}
For \(b\ge1\), identify the image of a chosen label with \(H\subset\Delta\).
Choose a complement \(k^b\). The stabilizer of the label is
\[
 J_H=\left\{\begin{pmatrix}1&T\\0&d\end{pmatrix}
       :T\in\Hom_k(k^b,H),\ d\in K_b\right\}.
\]
Here \(K_b\) acts on the complement and \(Z^H=K\times_{J_H} Z_H\).
The right Steinberg modules have the integral restriction formula
\begin{equation}\label{eq:res}
 \left.\eg R[K]\right|_{J_H}
 \cong\big(\eb R[K_b]\otimes_{R[K_b]} R[J_H]\big)^{\oplus p^{\binom h2}} .
\end{equation}
Indeed, on left modules the building product in
\cite[\S2, Proposition 10]{Sankar} tensors \(\St(H)\) with the direct
sum of the Steinberg modules of all complements. The stabilizer acts
trivially on \(\St(H)\), and the complements form \(J_H/K_b\).
Inversion converts the formula to right modules. The twist restricts to
the same quadratic character on \(K_b\) and is trivial on the shears.
Use the identity formula for \(h=0\) and augmented reduced homology in
dimension one.

To see the integral normalization, multiply the apartments of the two
blocks by the signed shuffles of their flags. The result is the
apartment for the concatenated bases. Varying the complement by shears
and the two bases by upper unitriangular matrices gives exactly the
matrices
\[
 \begin{pmatrix}u_h&T u_b\\0&u_b\end{pmatrix}
\]
of the full upper unitriangular group, each once. Each apartment has a
single chamber opposite the standard flag, with coefficient a signed
unit. Those chambers are permuted simply transitively by the upper
unitriangular group. Evaluation on them splits off these apartment
cycles, whose number is the Steinberg rank. They form a saturated
basis, so no division by \(p^{hb}\) enters \eqref{eq:res}.

Use mod \(p\) (co)homology throughout unless indicated, reduced for
based objects, so that \(H^*(\sus Z_+)=H^*(Z)\). For a right module \(M\) evaluation at the idempotent identifies
\(\Hom_{R[K]}(\eg R[K],M)=M\eg\). The cohomology on all labels is
coinduced from \(J_H\). Coinduction adjunction, \eqref{eq:res} and
induction adjunction give
\begin{equation}\label{eq:component}
 H^*(U\Phi^H F)\cong\big(H^*(Z_H)\eb\big)^{\oplus p^{\binom h2}} .
\end{equation}
This is a calculation of ordinary cohomology with its stable operations.
All maps between isotropy layers will come from the genuine spectrum
\eqref{eq:retract}.

\section[The twisted free module]{The twisted free module in codimension \(b\)}
\label{sec:free}
The algebra here is the quadratic specialization of the twisted
freeness calculation in \cite[Theorem 3.1(b)]{Mitchell}. We prove the
precise version we use, with the order of \eqref{eq:steinberg} and an
explicit generator.

\subsection{Operations and the finite quotient}
Let \(b\ge1\), \(Q=p^b\). Here \(\Delta\) also denotes the coproduct. We use the right coaction convention of
Milnor \cite[Lemma 6 and Theorems 2--3]{Milnor}, with Koszul signs
for tensor evaluation. The dual Steenrod algebra has
\begin{equation}\label{eq:milnor}
 \begin{aligned}
 \A_*&=k[\xi_1,\xi_2,\ldots]\otimes\Lambda(\tau_0,\tau_1,\ldots),\\
 |\xi_i|&=2(p^i-1),\qquad |\tau_i|=2p^i-1,\qquad \xi_0=1,\\
 \Delta\xi_i&=\sum_{j=0}^i\xi_{i-j}^{p^j}\otimes\xi_j,\qquad
 \Delta\tau_i=\tau_i\otimes1+\sum_{j=0}^i\xi_{i-j}^{p^j}\otimes\tau_j .
 \end{aligned}
\end{equation}
The finite subalgebra
\(\B_b=\A(b-1)=\langle\beta,P^{p^j}\mid 0\le j\le b-2\rangle\)
has dual
\begin{equation}\label{eq:dual}
 \Db=k[\xi_i\mid 1\le i<b]/(\xi_i^{p^{b-i}}\mid 1\le i<b)
                    \otimes\Lambda(\tau_0,\ldots,\tau_{b-1}).
\end{equation}
For \(b=1\) this means \(\B_1=\Lambda(\beta)\).

Here are details of the truncation. The even digits \(\xi_i^{p^j}\)
killed by the quotient have \(i+j\ge b\). Every cross term in their
coproduct has the same index sum on the left. The analogous check for
\(\tau_i\) with \(i\ge b\) shows that this is a Hopf quotient.
For \(b\ge2\) a primitive in the quotient has the form
\(f(\xi)+\sum_i\lambda_i\tau_i\), since extracting a lone \(\tau_i\)
on the left in its coproduct takes the exterior derivative in \(\tau_i\)
and gives a constant. Extracting a lone \(\xi_i\) on the left now gives
\(\partial_i f+\lambda_i\tau_0\) constant for \(i>0\). Thus
\(\lambda_i=0\) for \(i>0\), and \(f=\sum_i\mu_i\xi_i+Y^p\).
The coefficient of \(\xi_1\) on the right forces
\(\sum_i\mu_i\xi_{i-1}^p\) to be constant, excluding \(i>1\).
The remaining \(p\)-th power is in the injective Frobenius image of
the polynomial part for \(b-1\) and pulls back to a primitive there.
Induction from \(b=1\) gives precisely the primitive span of
\(\tau_0,\xi_1^{p^j}\) for \(0\le j\le b-2\). Its dual detects
indecomposables. Milnor's pairing identifies their representatives as
the displayed generators of \(\B_b\), which generate by positive degree
induction.

Set \(R_j=p^{b-j}-1\) for \(1\le j<b\), and put
\[
 \Xi_b=\prod_{j=1}^{b-1}\xi_j^{R_j},\qquad
 \Omega_b=\tau_0\cdots\tau_{b-1}\Xi_b .
\]
Write \(\opT_b\) for the operation dual to \(\Omega_b\). Then
\begin{equation}\label{eq:ell}
 \begin{aligned}
 \dim_k\B_b&=2^bp^{\binom b2},\\
 \ell_b=|\Omega_b|&=\sum_{i=0}^{b-1}(2p^i-1)
       +\sum_{j=1}^{b-1}2(p^j-1)(p^{b-j}-1).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:test}
If a graded left \(\B_b\)-module \(C\) has dimension \(\dim_k\B_b\)
and a homogeneous element \(g\) satisfies \(\opT_b g\ne0\), then \(g\)
freely generates \(C\).
\end{lemma}
\begin{proof}
Give a Milnor monomial length equal to the sum of its ordinary exponents,
counting each exterior generator once. In \(\Delta\Omega_b\) the endpoint
terms give all complementary pairs, with coefficients up to sign
\(\prod_j\binom{p^{b-j}-1}{a_j}\). These are nonzero since
\((1+T)^{p^d-1}=(1+T^{p^d})/(1+T)\) in characteristic \(p\).
Any cross term strictly increases the total length or vanishes.

For a nonzero homogeneous operation choose a monomial of greatest length
in its support. Left multiplication by the dual of the complementary
monomial gives a nonzero multiple of \(\opT_b\). Shorter terms cannot
pair, and at equal length only the chosen term pairs. Thus the graded
annihilator of \(g\) is zero. Compare dimensions.
\end{proof}

Extracting \(\tau_0\) on the left of the coproduct is exterior
differentiation in \(\tau_0\). The resulting complex pairs the monomials
with and without \(\tau_0\). Dualizing shows that \(\B_b\) is free over
the left subalgebra \(\Lambda(\beta)\).

\subsection{Dickson parameters and dimension}
Let \(S=k[u_1,\ldots,u_b]\) with \(|u_i|=2\), and let \(z_i\) be
degree-one exterior generators with \(\beta z_i=u_i\). The right action
on \(H^*(Bk^b)=\Lambda(z_1,\ldots,z_b)\otimes S\) is by pullback, so
\(u_i\cdot a=\sum_j a_{ij}u_j\), and likewise for \(z_i\). Define
\begin{equation}\label{eq:dickson}
 P_b(T)=\prod_{\lambda\in k^b}(T+\lambda\cdot u)
         =T^Q+\sum_{j=0}^{b-1}d_jT^{p^j}.
\end{equation}
The additive polynomial form follows inductively from
\(\prod_{\alpha\in k}(Z+\alpha x)=Z^p-Zx^{p-1}\). Write
\[
 C_b=\big(\Lambda(z_1,\ldots,z_b)\otimes S/(d_0,\ldots,d_{b-1})\big)\eb .
\]
The operations descend to this quotient. The total reduced power sends
each root \(x=\lambda\cdot u\) to \(x+x^p w\). Each coefficient in the
image of a \(d_j\) is a symmetric expression in all the roots with
zero constant term. It therefore lies in the ideal of their positive
elementary symmetric functions, which here is the parameter ideal.
Also \(\beta d_j=0\).

\begin{prop}\label{prop:free}
Let \(L_b=\det(u_j^{p^i})_{0\le i<b,\,1\le j\le b}\) be the Moore
determinant. In the right action convention above,
\begin{equation}\label{eq:generator}
 g_b=z_1\cdots z_b\,\frac{L_b^m}{u_1\cdots u_b},\qquad
 C_b=\B_b g_b\cong\Sigma^{\sigma_b}\B_b,\qquad
 \sigma_b=Q-1-b .
\end{equation}
\end{prop}
\begin{proof}
We first check the dimension. Each \(u_i\) satisfies \(P_b(u_i)=0\).
Thus \(S\) is finite over \(k[d_0,\ldots,d_{b-1}]\). By dimension these
parameters are algebraically independent. They form a regular sequence
in the polynomial ring \(S\) by the Cohen--Macaulay property. Lifting a
homogeneous basis of the quotient gives generators over the parameter
ring, and comparison of Hilbert series gives freeness of rank
\(\prod_{j=0}^{b-1}(Q-p^j)=|K_b|\).

Specialize the polynomial to \(T^Q-T\) over an algebraic closure.
Every ordered \(k\)-basis of \(\F_Q\) gives a distinct point. The number
of these points equals the free rank, so they exhaust the fiber and it
is reduced. The action on the points is simply transitive. Tensoring the
regular module with the exterior algebra under the diagonal action
gives \(2^b\) regular modules, by changing each coefficient by the
inverse group element. The idempotent image is a finite projective
module over the parameter ring and has constant rank on its connected
spectrum. At the zero fiber this gives
\[
 \dim_k C_b=2^bp^{\binom b2}=\dim_k\B_b.
\]

\smallskip
\noindent\emph{The projector.}
Each column of \(L_b\) is divisible by the corresponding \(u_j\).
Thus \(g_b\) is polynomial, of degree
\(2m(1+p+\cdots+p^{b-1})-b=Q-1-b\). We compute before taking the
parameter quotient. In the triangular sum of \eqref{eq:steinberg},
write an element as a diagonal times an upper unitriangular matrix.
The numerator of \(g_b\) transforms by \(\det^{m+1}\). Removing one
determinant from the denominator and multiplying by the character leaves
\(\det^{2m}=1\). The permutation factor on the numerator cancels
\(\sgn(\pi)\chi(\pi)\), and \((p-1)^b/c_b=1\) in \(k\).

It remains to sum the reciprocals of the products of the transformed
variables over all orderings and unitriangular matrices. For a first
variable \(u_i\) the first row contributes
\[
 \sum_{\lambda\in k^{b-1}}\frac{1}{u_i+\lambda\cdot u_{\ne i}}
                =\frac{\partial_i L_b}{L_b}.
\]
Indeed \(L_b\) as a polynomial in \(u_i\) has degree \(p^{b-1}\)
with exactly these linear factors, up to a leading coefficient
independent of \(u_i\). The remaining rows give
\(\prod_{j\ne i}u_j^{-1}\) by induction. Summing over \(i\) and using
\(\sum_i u_i\partial_i L_b=(1+p+\cdots+p^{b-1})L_b=L_b\) in \(k\)
gives \(\prod_i u_i^{-1}\). This proves \(g_b\eb=g_b\) as a polynomial
identity, hence also in the quotient.

\smallskip
\noindent\emph{The top operation.}
The coactions with values in \(\Db\) on \(u_i,z_i\) are respectively
\[
 U_i=u_i+\sum_{j=1}^{b-1}u_i^{p^j}\xi_j,\qquad
 z_i+\sum_{j=0}^{b-1}u_i^{p^j}\tau_j .
\]
In this quotient \(L_b(U)=L_b(u)\). Row \(s\), starting at zero, adds
only later rows \(s+j<b\), since \(\xi_j^{p^s}\) vanishes for \(s+j\ge b\).
The exterior product contributes \(\pm L_b\) at
\(\tau_0\cdots\tau_{b-1}\). Thus prior to imposing the Dickson relations,
\[
 y_b=\opT_b g_b=\pm[\Xi_b]\, L_b^{m+1}\prod_{i=1}^b U_i^{-1}.
\]
Brackets denote a coefficient. We invert the \(u_i\) in the original
polynomial ring and expand formally in the \(\xi_j\). Truncation does
not affect the specified coefficient, and the result is polynomial
because the original class was polynomial. All inversions precede
the parameter quotient.

Cramer's rule in the equations \(P_b(u_i)=0\) gives
\(L_b d_j\in(u_1^Q,\ldots,u_b^Q)\). Multiplication by \(L_b^m\)
followed by reduction modulo these powers therefore kills the parameter
ideal. Since \(2m+1=p\), it suffices to prove nonvanishing of
\begin{equation}\label{eq:kappa}
 \kappa_b=
 \left[\Xi_b\prod_{i=1}^b u_i^{Q-p^{i-1}}\right]\,
 L_b^p\prod_{i=1}^b U_i^{-1}.
\end{equation}
Up to overall sign this is a coefficient of \(L_b^m y_b\).
All the displayed \(u_i\)-exponents are strictly less than \(Q\).

\smallskip
\noindent\emph{Recursion.}
We have \(\kappa_1=1\). For \(b>1\) each term of \(L_b^p\) contains
one variable to the power \(Q\). Its inverse series starts at exponent
\(-1\). Only \(u_1\) can carry \(Q\), and it must contribute precisely
\(u_1^{-1}\) from the inverse. Expanding on the last row and first
column leaves \((-1)^{b-1}L_{b-1}(u_2,\ldots,u_b)^p\).

For \(i\ge2\) write \(U_i^{-1}=U_i^{p-1}U_i^{-p}\). The target exponent
of \(u_i\) is divisible by \(p\), as are its exponents in the minor and
in \(U_i^{-p}\). Thus the numerator selects zero copies of the linear
term \(u_i\), since it could select at most \(p-1\). The remaining
numerator is
\[
 \prod_{i=2}^b\left(\sum_{j=1}^{b-1}u_i^{p^j}\xi_j\right)^{p-1}.
\]
The target exponent of each \(\xi_j\) is congruent to \(p-1\) modulo
\(p\). The numerator has total \(\xi\)-degree \((b-1)(p-1)\), so
each exponent in this contribution is exactly \(p-1\).
In \(k(u)[\xi_1,\ldots,\xi_{b-1}]/(\xi_j^p)\) a linear change acts
on the one-dimensional top degree by the \((p-1)\)-st power of its
determinant. This follows on diagonal matrices, permutations and
elementary shears. The coefficient just selected is therefore
\(L_{b-1}^{p(p-1)}\).

After including the minor, the remaining series has factor
\(L_{b-1}^{p^2}\prod_{i=2}^b U_i^{-p}\). The required \(\xi_j\)-powers
are now \(p^{b-j}-p\), with last exponent zero, so set
\(\xi_{b-1}=0\). We have the \(p\)-th power of the lower-rank series
in \eqref{eq:kappa}. Dividing all remaining target exponents by \(p\)
gives precisely its lower-rank coefficient. Hence
\begin{equation}\label{eq:rec}
 \kappa_b=(-1)^{b-1}\kappa_{b-1}=(-1)^{\binom b2}.
\end{equation}
This proves \(\opT_b g_b\ne0\) in the quotient. Lemma~\ref{lem:test}
now gives \eqref{eq:generator}.
\end{proof}

\section[Gysin filtrations]{Gysin filtrations on the fixed components}
\label{sec:gysin}
We compute \eqref{eq:component} for \(b\ge1\) on the actual component.
For the splitting \(\Delta=H\oplus k^b\) write
\[
 \begin{gathered}
 H^*(B\Delta)=
 \Lambda(a_1,\ldots,a_h,z_1,\ldots,z_b)\otimes
 k[t_1,\ldots,t_h,u_1,\ldots,u_b],\\
 |a_i|=|z_j|=1,\qquad \beta a_i=t_i,\quad\beta z_j=u_j .
 \end{gathered}
\]
Each target weight block defines a vector bundle over \(B\Delta\).
Select orthonormal columns one at a time in the given Fourier basis of
the domain. Each stage uses the \(\Delta\)-Borel construction. After the
last column the translation action is free and the construction is
equivalent to \(Z_H\).

\subsection{The order of the columns}
For \(\lambda\in H^\vee\) let \(t(\lambda)=\sum_i\lambda_i t_i\).
With the convention \(\prod(T+\text{Chern root})\), the zero and the
nonzero weight blocks have Chern polynomials respectively
\begin{equation}\label{eq:weights}
 P_b(T)/T,\qquad
 P_b(T+t(\lambda))=P_b(T)+P_b(t(\lambda))\quad(\lambda\ne0).
\end{equation}
Each chosen column supplies a trivial line. At remaining complex rank
\(v\) the Euler class is therefore the pullback of \(c_v\) of the
original block.

First complete the zero-weight block. As \(v\) decreases from \(Q-1\)
to \(1\), the only nonzero candidates are \(d_j\) at \(v=Q-p^j\).
Next choose just the first column in each of the \(h\) blocks for a
basis of \(H^\vee\). At \(v=Q\) their Euler classes reduce to
\(t_1^Q,\ldots,t_h^Q\). This step is empty if \(h=0\).
Choose all remaining columns in any order. The other first-column
classes vanish by \(P_b(t(\lambda))=\sum_i\lambda_iP_b(t_i)\).
Subsequent columns have Euler classes zero or pulled back from the
previously killed parameters.

These vanishings hold in the whole cohomology group. Indeed each
unit sphere bundle pulls its Euler class to zero by the tautological
section. The \(r\) candidate nonzero steps form a regular sequence on
the base by \eqref{eq:dickson} and monicity in the new variables. We
next check this property through the intervening extensions.

\subsection{Operations and strictness}
Use a right \(E\Delta\)-model. An element \(a\in K_b\) acts by
\([e,f]\mapsto[ae,af]\) over \(Ba\), using the functorial action on
the universal bundle. Thus pullback fixes \(a_i,t_i\) and acts on
\(z_j,u_j\) by the row convention of Section~\ref{sec:free}.
All previously chosen lines are equivariantly trivial for this action.

By \eqref{eq:weights} each original block has \(c_j=0\) for
\(0<j<qp^{b-1}\). This persists after removing trivial lines. The
complex Thom class lifts integrally, so \(\beta\) kills it. For a line
with first Chern class \(x\) the Thom class \(w\) satisfies
\(P^1w=x^q w\) and \(P^a w=0\) for \(a>1\), by instability and the Thom
product formula. By splitting and Cartan, the coefficient of \(P^a\)
on the Thom class of a bundle is the \(a\)-th elementary symmetric
function of the \(q\)-th powers of its roots. Its Chern weight is
\(qa<qp^{b-1}\) for \(1\le a\le p^{b-2}\) when \(b\ge2\).
All positive generators of \(\B_b\) therefore kill the Thom class.
For \(b=1\) only \(\beta\) is required. The Gysin sequences respect
\(\B_b\), with the graded suspension signs, as well as \(K_b\) and the
action of the base ring.

Induct on the columns, maintaining a finite filtration of the current
cohomology \(M\) with quotients suspensions of the base ring modulo the
regular relations already imposed. Start with a single quotient.
At a regular step, multiplication by the Euler class is injective on
each quotient. It is then injective and strict on \(M\). Indeed if
an image had lower filtration than its source, the leading nonzero
component would be killed. The next cohomology is the cokernel with
the corresponding quotient filtration. At a zero step the Gysin sequence
takes the form
\begin{equation}\label{eq:gysin}
 0\longrightarrow M\longrightarrow M_{\mathrm{new}}
       \longrightarrow\Sigma^{2v-1}M\longrightarrow0 .
\end{equation}
Splice the given filtration with the preimages of the filtration on
the quotient. This induction requires no choice of a splitting of
\eqref{eq:gysin}. In particular the relations used at each stage hold
on the entire module.

\subsection{Freeness, dimensions and extremal degrees}
\begin{prop}\label{prop:branch}
For \(H\) of codimension \(b\ge1\), the module \(H^*(U\Phi^H F)\)
is free over \(\B_b\). It has total dimension
\(\ex=2^Dp^{\binom r2}\). Its first and last nonzero degrees are
\(\sigma_b\) and \(m_b-\sigma_b\), each of dimension \(p^{\binom h2}\).
The same total dimension \(\ex\) holds at \(G\).
\end{prop}
\begin{proof}
Let \(\mathcal S_b\) be the list of \(D-r\) shifts \(2v-1\) from zero
steps, with repetitions distinguished by position. Project the
filtration using \eqref{eq:component} and exactness of idempotent images.
For each subset \(I\) of positions the corresponding quotient, with
multiplicity \(p^{\binom h2}\), is
\begin{equation}\label{eq:graded}
 \Sigma^{\sum_{\nu\in I}(\mathcal S_b)_\nu}
 \left(\bigotimes_{i=1}^h
    \big(\Lambda(a_i)\otimes k[t_i]/(t_i^Q)\big)\right)\otimes C_b .
\end{equation}
The complement group acts only on the \(z,u\)-factor before projection.
The operations on the tensor factors are induced from the base and
use Cartan. Proposition~\ref{prop:free} makes each quotient free. Indeed
for a Hopf algebra the map
\(a\otimes y\mapsto\sum a_{(1)}\otimes a_{(2)}y\)
converts the action on the regular factor alone to the diagonal action,
with inverse given by applying the antipode to \(a_{(2)}\).
Graded projectivity splits the successive extensions as \(\B_b\)-modules.

The total dimension is
\[
 2^{D-r}p^{\binom h2}(2Q)^h\,2^bp^{\binom b2}=2^Dp^{\binom r2},
\]
which agrees with \eqref{eq:top}. The sum of \(2v-1\) over all columns is
\(m_b\) by summing the odd integers in each block. The \(h\) regular
first-column steps each contribute \(2Q-1\), the top degree of the
corresponding \(a_i,t_i\)-factor. The other \(b\) regular steps satisfy
\begin{equation}\label{eq:sumreg}
 \sum_{j=0}^{b-1}\big(2(Q-p^j)-1\big)=2\sigma_b+\ell_b .
\end{equation}
For example, with \(S_b'=(Q-1)/q\), the second sum in \eqref{eq:ell}
is \(2((b-1)(Q+1)-2(S_b'-1))\), giving \eqref{eq:sumreg}.
The free factor has endpoints \(\sigma_b,\sigma_b+\ell_b\).
The empty and full subsets in \eqref{eq:graded} now give the two stated
degrees and their multiplicities.
\end{proof}

\section[Borel cohomology]{The residual action and Borel cohomology}
\label{sec:borel}
Let \(H<G\), \(E=G/H\) as above, and set \(T_0=U\Phi^H Y_t\),
where \(Y_t=\Sigma^{-t}F\). We use all labels of \(Z^H\) together.
For a naive \(E\)-spectrum \(W\) let \(W_{hE}\) denote its homotopy orbits.

\begin{lemma}\label{lem:edge}
Restriction \(H^*((T_0)_{hE})\to H^*(T_0)\) is surjective and admits
a graded \(\B_b\)-linear section.
\end{lemma}
\begin{proof}
Write \(H^*(BE)=\Lambda(E^\vee)\otimes P_E\), where
\(P_E=\Sym(\beta E^\vee)\). Choose one nonzero element on each line
of \(E^\vee\) and let \(s_E\) be the product of their Bocksteins.
For the inclusion \(Z^G\subseteq Z^H\) each relative orbit cell has a
proper stabilizer in \(E\). Some chosen linear form restricts to zero
on that stabilizer. Hence \(s_E\) kills the Borel cohomology of each
relative cell. By the finite cellular filtration restriction becomes an
isomorphism after inverting \(s_E\). This argument commutes with the
projector and the ordinary shift.

The elementwise phase homotopies give trivial local coefficients.
The Borel spectral sequence is the corresponding retract and shift
of the spectral sequence of the actual space, with
\begin{equation}\label{eq:serre}
 E_2^{*,*}=H^*(BE)\otimes H^*(T_0)
       \ \Longrightarrow\ H^*((T_0)_{hE}) .
\end{equation}
Its initial page is free of rank \(2^b\ex\) over \(P_E\) by
Proposition~\ref{prop:branch}. The abutment has the same rank by the
localization just proved, since the top fixed space has trivial
\(E\)-action and the projected top dimension is \(\ex\).

For clarity, the rank comparison uses a finite filtration on the
whole graded module. Fiber degrees are bounded above and below. In
total degree \(j\) the skeletal filtration \(F^a H^j\) converges and
is finite, with nonpositive indices extended by the whole group.
Set \(W_iH^j=F^{j-i}H^j\). Multiplication by a base polynomial raises
the skeletal index by its degree by the spectral sequence pairing.
Thus \(W_i\) is a finite \(P_E\)-filtration with associated quotients
the rows of the terminal page. A first nonzero differential would have
nonzero image in a free \(P_E\)-module, hence positive rank. Subsequent
pages could only decrease rank. The equality of ranks proves collapse.
The edge is therefore onto. It respects stable operations, and its
target is free over \(\B_b\), so it has the required section.
\end{proof}

\begin{prop}\label{prop:tensor}
For any naive \(E\)-spectrum \(W\) with finite underlying spectrum,
a choice of section as in Lemma~\ref{lem:edge} gives an isomorphism
\begin{equation}\label{eq:tensor}
 H^*(W_{hE})\otimes H^*(T_0)
        \ \xrightarrow{\ \cong\ }\ H^*((W\sm T_0)_{hE})
\end{equation}
with diagonal \(\B_b\)-action. In particular the target is free over
\(\B_b\).
\end{prop}
\begin{proof}
Write \(\theta\) for the section. Use an entire finite homogeneous
\(k\)-basis \(x_i\) of \(H^*(T_0)\). By the adjunction between homotopy
orbits and constant actions, followed by extension to \(Hk\)-modules,
the classes \(\theta x_i\) give a morphism
\[
 Hk\sm T_0\longrightarrow\bigoplus_i\Sigma^{|x_i|}Hk
 \quad\text{in }\operatorname{Fun}(BE,\operatorname{Mod}_{Hk}).
\]
The right side has constant action. Forgetting the action gives an
equivalence by evaluation on the dual basis, so the morphism is an
equivalence in the functor category. Smash with \(W\), take homotopy
orbits and dualize into \(Hk\) in each degree to obtain
\eqref{eq:tensor}.

On \(\alpha\otimes x\) the map pulls \(\alpha\times\theta x\) back along
the common-coordinate diagonal
\[
 (W\sm T_0)_{hE}\longrightarrow W_{hE}\sm (T_0)_{hE}.
\]
Indeed the adjoint to a map out of homotopy orbits is evaluated on
the same free \(EE\) coordinate in both factors, using multiplication
on \(Hk\). Cartan and linearity of \(\theta\) give the claimed action.
The Hopf algebra change of basis in Proposition~\ref{prop:branch} proves
freeness.
\end{proof}

The coherent equivalence here is specific to \(Hk\)-modules.
The section at each subgroup is used only to calculate a layer.
No compatibility of these choices along flags is required.

\section[The isotropy filtration]{The isotropy filtration and its layers}
\label{sec:family}
Put \(\cF_i=\{H\le G\mid\rk H\le i\}\) and \(E\cF_{-1}=\varnothing\).
Write \(\widetilde E\cF\) for the cofiber of \(E\cF_+\to S^0\). For
a genuine \(G\)-spectrum \(X'\) form ordinary spectra
\begin{equation}\label{eq:families}
 \begin{aligned}
 S_i(X')&=(E\cF_{i,+}\sm X')^G,\qquad
 S_{-1}(X')=0,\qquad S_r(X')=(X')^G,\\
 A_i(X')&=\cofib\big(S_{i-1}(X')\to S_i(X')\big)
     \simeq\bigvee_{\rk H=i}(U\Phi^H X')_{h(G/H)} .
 \end{aligned}
\end{equation}
The superscript \(G\) here denotes categorical fixed points. The last
quotient is \(\Phi^G X'\).

For the layer formula, put
\[
 Z'_i=E\cF_{i,+}\sm\widetilde E\cF_{i-1}\sm X',\qquad
 \mathcal N_H=\{J\le G\mid H\nsubseteq J\}.
\]
Exactness identifies \(A_i(X')\) with \((Z'_i)^G\). Only rank \(i\)
geometric fixed points of \(Z'_i\) can survive. The natural map
\[
 Z'_i\longrightarrow
 \prod_{\rk H=i}\big(\widetilde E\mathcal N_H\sm Z'_i\big)
\]
is a geometric fixed-point equivalence for each subgroup and hence a
genuine equivalence. On the \(H\)-factor take categorical \(H\)-fixed
points first. The localization computes geometric \(H\)-fixed points,
\((E\cF_i)^H\) is a free contractible \(G/H\)-space, and
\(\widetilde E\cF_{i-1}\) contributes the unit. This gives
\(E(G/H)_+\sm\Phi^H X'\). Taking categorical \(G/H\)-fixed points and
applying the finite-group Adams isomorphism yields \eqref{eq:families}
with no adjoint shift. For detection see \cite[Proposition 2.52]{HHR}.
The smash comparison on cofibrant inputs and the identification of the
derived functor are \cite[Propositions 2.53(iii) and 2.55]{HHR}.
For localization and the Adams isomorphism see \cite[\S2(H),(J)]{BS}
and \cite[Main Theorem 1.7]{RV}, respectively.

The connecting map at stage \(i\) takes values in the whole
\(\Sigma S_{i-1}(X')\). The layer calculation keeps this target, including
all earlier extensions.

\subsection{The unit sphere}
Suppose \eqref{eq:pair} holds. Let \(n\ge1,\ N=n+d\) and
\(T=\sug S(NV)_+\), where \(S(NV)\) is the unit sphere.
Write \(D_G\) for genuine duality and set
\[
 B_i'=S_i(D_GT\sm Y_t).
\]
Since \(S(NV)^G\) is empty, the last quotient vanishes and
\(\pi_0 B_{r-1}'=[T,Y_t]^G\). At \(i=r-b\), \(1\le b\le r\), write
\(E=G/H\) for each subgroup of rank \(i\). Its layer summand is
\begin{equation}\label{eq:layer}
 T'_H=(W_H\sm T_0)_{hE},\qquad
 W_H=U D_E\big(\Sigma^\infty_E S(NV^H)_+\big),\qquad
 T_0=U\Phi^H Y_t .
\end{equation}
This follows from monoidality and finite duality. Its cohomology is
free over \(\B_b\) by Proposition~\ref{prop:tensor}. The ordinary unit
sphere has dimension \(N(Q-1)-1\), so the dual starts in degree
\(1-N(Q-1)\). Homotopy orbits use nonnegative skeletal degrees.
Consequently
\begin{equation}\label{eq:a}
 H^j(T'_H)=0\quad(j<a_b),\qquad
 a_b=1-N(Q-1)+\sigma_b-t .
\end{equation}

\subsection{Finiteness}
All \(T'_H\) are bounded below, have finite \(p\)-groups in each stem,
and have degreewise finite mod \(p\) homology. Indeed \(U\Phi^H F\)
is finite locally, and its cohomology is free over \(\Lambda(\beta)\).
A generator of a free summand in \(R\)-cohomology would reduce to
a Bockstein cycle which cannot be a boundary, since boundaries reduce
from integral \(p\)-torsion. Here the injection of integral cohomology
modulo \(p\) into mod \(p\) cohomology separates that free class from
the torsion summands. Thus there is no rational part. Smashing with a
finite local spectrum preserves rational triviality and finite generation
in every stem. The homotopy-orbit spectral sequence for the finite
group \(E\) has finitely many terms in each total degree by the lower
bound, all finite \(p\)-groups. The analogous homology argument gives
degreewise finiteness. The same conclusions follow for the \(B_i'\) by
the finite filtration.

\section[An Adams estimate]{An Adams estimate for all codimensions}
\label{sec:adams}
Here we use the ordinary mod \(p\) Adams tower. Its role is to control
exponents after the finite-group Adams isomorphism has identified
the layers.

\subsection{From the second page to one structure map}
Let \(T'\) be any bounded below spectrum with finite \(p\)-groups in
each stem and degreewise finite mod \(p\) homology. Define
\[
 \cI=\fib(S^0_{(p)}\to Hk),\qquad T'(s)=\cI^{\sm s}\sm T'.
\]
Use the triangles
\begin{equation}\label{eq:triangle}
 T'(s+1)\longrightarrow T'(s)\xrightarrow{j_s}Hk\sm T'(s)
           \xrightarrow{k_s}\Sigma T'(s+1)
\end{equation}
and the indexing
\(E_1^{s,u}=\pi_{u-s}(Hk\sm T'(s))\), \(d_1=j_{s+1}k_s\)
with suspension understood. Compare the exact couple of
\cite[(3.2)]{HPS}. After smashing with \(Hk\) the unit splits by
multiplication. Thus we have short exact sequences of comodules
\[
 0\to\Sigma^s H_*T'(s)\to\Sigma^s H_*(Hk\sm T'(s))
             \to\Sigma^{s+1}H_*T'(s+1)\to0 .
\]
The middle terms are cofree over \(\A_*\). Splicing these sequences
and taking coinvariants gives the \(E_1\) complex. In detail, for an
\(Hk\)-module the Hurewicz map identifies its homotopy with the
coinvariants in homology, as seen on a wedge of suspensions of \(Hk\).
The identification by Hurewicz is natural for the underlying spectrum
maps. Consequently
\begin{equation}\label{eq:cotor}
 E_2^{s,u}=\Cotor_{\A_*}^{s,u}(k,H_*T').
\end{equation}

\begin{lemma}\label{lem:step}
Let \(l\ge0\). If \(E_2^{s,s+i}=0\) for all \(s\ge l+1\), then
\(\pi_i T'(l+1)\to\pi_i T'(l)\) is zero.
\end{lemma}
\begin{proof}
First we show that the image at \(l\) is eventually zero. The fiber
\(\cI\) is connective, so replacing \(T'\) by \(\tau_{\le i}T'\) does
not change the \(i\)-th homotopy group at any stage. The truncation
has a finite filtration with
\(C_i=\sum_{j\le i}\operatorname{length}_R\pi_jT'\)
suspended \(Hk\)-quotients. This follows by refining the Postnikov
filtration using composition series. For \(Hk\) one structural step
is null since the unit into \(Hk\sm Hk\) has a retraction.

In a triangle, if the quotient is killed by \(v\) steps then the
\(v\)-step map of the middle object lifts to the subobject by exactness.
Smash the lift with \(\cI^{\sm u}\). If \(u\) steps kill the subobject,
naturality makes the \((u+v)\)-step map of the middle object zero.
Induction and another smash with \(\cI^{\sm l}\) show that the image
from \(l+C_i\) at \(l\) on \(\pi_i\) is zero. The symmetry of the smash
product permits grouping the factors in this order.

Now take \(x\in\pi_i T'(s)\) with \(s\ge l+1\).
The class \(j_s x\) is a \(d_1\)-cycle. By hypothesis it is
\(j_s k_{s-1}y\) for some \(y\in E_1^{s-1,s+i}\).
Subtracting \(k_{s-1}y\) preserves the image at stage \(s-1\) and
all lower stages by \eqref{eq:triangle}. The difference lifts to
stage \(s+1\). Repeating puts the same image at \(l\) in the eventual
zero image. This proves the required statement on the single stem.
\end{proof}

\subsection{A filtration of the dual Steenrod algebra}
\begin{prop}\label{prop:loss}
Suppose \(H^*T'\) is free over \(\B_b\) and vanishes below \(a\).
With \(Q=p^b\), put
\[
 H_b=2Q-1,\qquad \delta_b=\sum_{j=0}^{b-1}(2p^j-1)=2(Q-1)/q-b .
\]
Then
\begin{equation}\label{eq:loss}
 E_2^{s,u}\ne0\ \Longrightarrow\ u\ge H_b s+a-\delta_b .
\end{equation}
\end{prop}
\begin{proof}
Expand the powers in each Milnor monomial in base \(p\). The even digit
\(x_{ij}=\xi_i^{p^j}\), \(i\ge1,\ j\ge0\), has multiplicity between
\(0\) and \(p-1\). Call a digit or an exterior generator retained when
it survives in \(\Db\). Assign weights additively on monomials by
\begin{equation}\label{eq:weight}
 w(x_{ij})=
 \begin{cases}
 0&i+j<b,\\
 2(p+1)^j&i+j\ge b,
 \end{cases}
 \qquad
 w(\tau_i)=
 \begin{cases}
 0&i<b,\\
 1&i\ge b .
 \end{cases}
\end{equation}
Filter decreasingly by weight at least a given value, with weight zero
on the coefficient comodule \(H_*T'\).

Carrying an even digit never lowers weight. A carry across the boundary
or among missing digits strictly increases it, since \(p+1>p\).
In a proper cross term of \(\Delta x_{ij}\) the left digit is
\(x_{i-v,j+v}\) for \(0<v<i\). Its index sum stays \(i+j\), so for a
missing digit its left weight alone strictly increases. For a retained
digit both sides are retained. A missing odd generator has left weight
at least two in each cross term, and a retained odd generator has only
retained terms. These assertions follow directly from \eqref{eq:milnor}.

The associated graded coalgebra is therefore the tensor product of
\(\Db\) and the primitive factors for all missing digits, truncated at
the \(p\)-th power for even digits and exterior for odd ones. The
weight-zero part retains the full quotient coproduct \eqref{eq:dual}.
The coefficient coaction becomes the one through this quotient.
It is cofree over \(\Db\) with cogenerators in degrees at least \(a\),
by degreewise duality and the stated freeness.

In each internal degree \(u\) the normalized cobar complex has length
at most \(u-a\), with finite-dimensional terms and a finite weight
filtration. The cohomology of the associated graded complex thus bounds
the support in \eqref{eq:cotor}. By the tensor product formula over
\(k\) the retained factor contributes only length zero. Only finitely
many missing factors occur in a fixed internal degree.

\smallskip
\noindent\emph{The contribution of the missing factors.}
For an exterior primitive of odd degree \(d'\), the resolution by
repeated multiplication by its dual generator gives degree \(vd'\)
in length \(v\). The smallest missing odd degree is \(H_b\).
For an even missing digit,
\[
 d'=2(p^i-1)p^j,\qquad i+j\ge b .
\]
Its truncated primitive coalgebra has dual \(k[x]/(x^p)\), since the
factorials through \((p-1)!\) are units. The resolution alternating
\(x,x^{p-1}\) gives degree \((pv+\epsilon)d'\) in length
\(2v+\epsilon\), \(\epsilon\in\{0,1\}\). The difference from
\(H_b(2v+\epsilon)\) is
\[
 v(pd'-2H_b)+\epsilon(d'-H_b).
\]
Since \(d'\ge2(p-1)p^{b-1}\), we have
\(pd'-2H_b\ge2(p-3)Q+2>0\). Only a final unpaired step can decrease
the estimate, at most once for each factor. For \(i+j>b\) one has
\(d'\ge2(p-1)Q>H_b\). For \(i+j=b\) the degree is \(2(Q-p^j)\),
with shortfall \(2p^j-1\). Summing these \(b\) shortfalls gives
\(\delta_b\), proving \eqref{eq:loss}.
\end{proof}

The net contribution of the initial free degree is
\begin{equation}\label{eq:net}
 \sigma_b-\delta_b=(p-3)\frac{Q-1}{q}\ge0 .
\end{equation}
At \(p=3\) this is an exact cancellation for every codimension.

\section[Successive descent]{Successive descent and genuine degree maps}
\label{sec:descent}
We now use the same \(\cI^{\sm s}\) on every term of every triangle in
\eqref{eq:families}. In particular all structure maps are natural in the
spectrum, independently of the auxiliary choices in Borel cohomology.

\begin{prop}\label{prop:criterion}
Suppose a pair \eqref{eq:pair} is given. Take \(N=n+d\), \(n\ge1\),
and an integer \(s\ge r\). For each \(1\le b\le r\) put
\begin{equation}\label{eq:mu}
 s_b=s-b+1,\qquad
 \mu_b=1-t+(Q-1)(2s_b-N)+\sigma_b-\delta_b,\qquad Q=p^b .
\end{equation}
If every \(\mu_b>0\), then \(p^s[T,Y_t]^G=0\), and there exists a
genuine map \(f_n\in M_n\) with
\[
 \deg\Phi^G f_n=p^s,\qquad f_na_{nV}=p^{s-1}\Theta_r .
\]
\end{prop}
\begin{proof}
Equation \eqref{eq:a} gives
\(\mu_b=(H_b-1)s_b+a_b-\delta_b\).
By \eqref{eq:loss}, for every summand \eqref{eq:layer} in this
codimension one has \(E_2^{v,v}=0\) for \(v\ge s_b\).
Lemma~\ref{lem:step} therefore kills the structure map on \(\pi_0\)
from \(s_b\) to \(s_b-1\) on the entire quotient \(A_{r-b}\).

Start with any element of \(\pi_0 B_{r-1}'(s)\). At step \(b\), first
send the current element of \(\pi_0 B_{r-b}'(s_b)\) down one Adams
stage. Its image in the quotient at that stage is zero. Exactness
therefore gives a preimage in
\[
 \pi_0 B_{r-b-1}'(s_b-1).
\]
The square formed by the family inclusion and the Adams structure map
commutes. Thus any such preimage has the same image at the bottom of
the original tower. The equality \(s_b-1=s_{b+1}\) for \(b<r\)
allows iteration. After \(r\) steps the family term is \(B_{-1}'=0\).
It follows that the image of \(\pi_0 B_{r-1}'(s)\) at stage zero is zero.
The scalar \(p:S^0_{(p)}\to S^0_{(p)}\) lifts through \(\cI\), since
its composite with the unit into \(Hk\) is zero. Smashing \(s\) such
lifts proves the asserted exponent bound.

Finally apply \([-,Y_t]^G\) to
\(T\to S^0\xrightarrow{a_{NV}}S^{NV}\).
The restriction of \(p^s\eta\) to \(T\) vanishes. Thus there is
\(u:S^{NV}\to Y_t\) with \(ua_{NV}=p^s\eta\). Set
\begin{equation}\label{eq:true}
 f_n=\Sigma^{-dV}(\eps u):S^{nV}\longrightarrow S^0 .
\end{equation}
On top geometric fixed points \(a_{NV}\) is the identity.
Use \eqref{eq:pair} and \eqref{eq:return} to conclude.
\end{proof}

\subsection{Two bounds from cellular extensions}
The two applications below already prove bounded error without the
last obstruction calculation.

First take \(t=0,\ d=2P\). In Lemma~\ref{lem:pair} the excess of the
fixed target dimension over \(m_b\) is
\((P+2)(Q-1)-D\ge P+5>0\). Put \(s=\lfloor n/2\rfloor+P+r\).
Then \(2s_b-N\ge2(r-b)+1\), so \eqref{eq:net} gives \(\mu_b\ge Q>0\).
Thus
\begin{equation}\label{eq:coarse}
 e_n(p,r)\le\floor{n/2}+P+r .
\end{equation}

Next take \(t=D,\ d=P-2\). Every fixed dimension inequality in
Lemma~\ref{lem:pair} is an equality. Now \(N=n+P-2\ge D\ge2r\).
Put \(s=\lceil(N+L)/2\rceil\), so \(s\ge r\). We use
\begin{equation}\label{eq:num}
 L-\frac D{Q-1}
 =\frac D{Q-1}\left(\frac{Q-1}{q}-1\right)
 \ge\sum_{j=1}^{b-1}p^j\ge3(b-1).
\end{equation}
Since \(2s_b-N\ge L-2(b-1)\), we have
\((Q-1)(2s_b-N)\ge D\). Thus every \(\mu_b\ge1\), giving
\begin{equation}\label{eq:ceiling}
 e_n(p,r)\le\ceil{\frac{n+P-2+L}{2}} .
\end{equation}
To save the possible final factor \(p\), we decrease \(t\) by \(q\)
and use a stable lift.

\section[The floor bound]{The bottom obstruction and the floor bound}
\label{sec:floor}
Assume \(r\ge2\) and take
\[
 t=D-q,\qquad d=P-2,\qquad J=D_GF\sm S^{t+dV}.
\]
The last triangle of \eqref{eq:families} gives an exact sequence
\begin{equation}\label{eq:obseq}
 [F,S^{t+dV}]^G=\pi_0 J^G\longrightarrow
 \pi_0\Phi^G J=[\Phi^G F,S^t]\xrightarrow{\partial}
 \cO,\qquad \cO=\pi_{-1} S_{r-1}(J).
\end{equation}
We need the size of the target of \(\partial\). Its image need not be
known.

\begin{lemma}\label{lem:ob}
The full target in \eqref{eq:obseq} is
\(\cO\cong k^{\,L p^{\binom{r-1}{2}}}\).
\end{lemma}
\begin{proof}
Write \(J'_H=U\Phi^H J\) for \(H<G\).
By Proposition~\ref{prop:branch} and finite duality, the least degree
of nonzero mod \(p\) cohomology is
\begin{equation}\label{eq:minJ}
 t+d(Q-1)-(m_b-\sigma_b)=\sigma_b-q.
\end{equation}
This is nonnegative for \(b\ge2\). For \(b=1\) it equals \(-1\)
and the dimension there is \(p^{\binom{r-1}{2}}\).
The same lower bound holds for homotopy. Otherwise take the first
nonzero homotopy group of this finite local spectrum. Stable Hurewicz
identifies it with the bottom \(R\)-homology group, and Nakayama's lemma
gives nonzero mod \(p\) homology there, a contradiction.

For \(b=1\), duality preserves \(\Lambda(\beta)\)-freeness since
the dual Bockstein is the signed transpose. Thus \(\beta\) is injective
in degree \(-1\). Hurewicz and the universal coefficient sequence give
\[
 H^{-1}(J'_H;A)\cong\Hom_R(\pi_{-1}J'_H,A),
       \qquad A=k\ \text{or}\ R/p^2R .
\]
A free cyclic summand or one of order at least \(p^2\) would give a
nonzero mod \(p\) homomorphism lifting to \(R/p^2R\), in the kernel of
\(\beta\). Thus \(\pi_{-1}J'_H\) is elementary abelian of the indicated
dimension.

Homotopy orbits preserve the lower bound. In the lowest degree their
spectral sequence gives precisely
\(H_0(E;\pi_{-1}J'_H)\) for \(b=1\). The elementwise phase homotopies
of Section~\ref{sec:frames} and the positive orientation of the action
of an odd order group on a real sphere give trivial action on this
group. Consequently the coinvariants keep the entire bottom group.
By \eqref{eq:families}, \(S_{r-2}(J)\) is connective, so exactness gives
\[
 \cO\cong\bigoplus_{[G:H]=p}\pi_{-1}J'_H .
\]
There are \(L\) hyperplanes. This computes the target.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
The lower bound, layer zero and rank one were handled in
Section~\ref{sub:marks}. In rank one \(P-2+L=p-1\ge2\), so the
claimed upper bound follows there too. Continue with \(r\ge2\).
The splitting \eqref{eq:top} provides
\begin{equation}\label{eq:count}
 M=\binom Dq p^{\binom r2}>L p^{\binom{r-1}{2}}
\end{equation}
sphere coordinates of dimension \(t=D-q\), since
\(1\le q<D\) and \(\binom Dq\ge D>L\).
Their dual projections span a free direct summand \(R^M\) in
\([\Phi^G F,S^t]\). Restrict \(\partial\) to this summand. If its kernel
were contained in \(pR^M\), its image would have \(k^M\) as a quotient.
This contradicts Lemma~\ref{lem:ob} and \eqref{eq:count}. Hence a vector
with a unit coordinate lies in the actual kernel over \(R\). This uses
no surjectivity of \(\partial\).

By \eqref{eq:obseq} that vector lifts to a genuine map
\(F\to S^{t+dV}\). For the incoming maps compose the stable torus
sections of Section~\ref{sec:frames}, each on the same label and
coordinate as its projection, with \(\pi_F\).
At the top these maps span the \(t\)-dimensional coordinate module of
the summand. Indeed the projector acts on the free label module alone,
and its map to its image is split surjective over \(R\). Pair the
primitive vector with a linear combination of these incoming maps
giving a unit, and rescale to degree one. After shifting by \(-t\)
this is \eqref{eq:pair}.

Take \(s=\lfloor(N+L)/2\rfloor\ge r\). Then
\(2s_b-N\ge L-1-2(b-1)\), so
\[
 \mu_b\ge 1+q-D+(Q-1)\big(L-1-2(b-1)\big).
\]
For \(b=1\) the right side is \(1\). For \(b\ge2\),
\(3(b-1)\ge1+2(b-1)\), so \eqref{eq:num} makes it at least \(1+q\).
Proposition~\ref{prop:criterion} gives the degree \(p^s\) in the
original group \(M_n\), proving \eqref{eq:bound}.
\end{proof}

\section[Inverse limits]{Inverse limits before and after completion}
\label{sec:limits}
This section uses the original bonding maps. Its conclusions do not
depend on the explicit upper bound.

\begin{proof}[Proof of Theorem~\ref{thm:limits}]
Discard the initial term \(n=0\), which does not affect either limit.
By \cite[Lemma 1.2 and Theorem 2.1]{GQ}, \(M_n\) is finitely generated
over \(R\), and rationally the degree map is an isomorphism. Indeed
the source is finite, so one may rationalize the target to compute
maps rationally. In the decomposition by geometric fixed points and
Weyl invariants, every \(H<G\) contributes zero because \(n\dim V^H>0\).
The remaining term is the ordinary degree at \(G\). In particular
\(K_n^{\deg}=\ker(\deg\Phi^G:M_n\to R)\) is finite and \(I_n\ne0\)
for \(n\ge1\). The degree kernel at zero can have a free part.

\smallskip
\noindent\emph{The ordinary inverse limit.}
Let \(S_p^\wedge\) denote the ordinary completed sphere, and let
\(\fun\) be the ordinary function spectrum. For the compact pointed
\(G\)-space \(S^{nV}\) use the Segal comparison in
\cite[Proposition 2.2.11, proof, arXiv v3, p.~15]{BHZ}. In our notation it gives
\begin{equation}\label{eq:segal}
 \widehat M_n\cong\pi_0\fun(C_n,S_p^\wedge),\qquad
 C_n=\sus(EG_+\sm_G S^{nV}).
\end{equation}
In fact the left side there is \(\Z_p\) tensored with the zeroth
genuine homotopy group of the dual of the suspension spectrum. For
this space it is precisely \(\Z_p\otimes_R M_n\), since tensoring with
\(\Z_p\) absorbs localization at \(p\). Finite generation identifies it
with algebraic \(p\)-completion. The comparison is natural in pointed
\(G\)-maps. The zero section \(S^{nV}\to S^{(n+1)V}\) induces
\(C_n\to C_{n+1}\), whose precomposition is the bonding map on the
right. We use only this comparison in the proof of the proposition.

The spectrum \(C_n\) is the suspension spectrum of the Thom space of
the bundle \(EG\times_G nV\) over \(BG\). Its cells start in degree
\(nD\), which tends to infinity. Hence \(\hocolim_n C_n\simeq0\) by
commutation of homotopy groups with filtered homotopy colimits.
Mapping into \(S_p^\wedge\) gives a contractible homotopy inverse limit.
For \(D_n'=\fun(C_n,S_p^\wedge)\) the Milnor sequence
\[
 0\longrightarrow\limone_n\pi_1D_n'
 \longrightarrow\pi_0\holim_n D_n'
 \longrightarrow\lim_n\pi_0D_n'\longrightarrow0
\]
gives \(\lim_n\widehat M_n=0\). Each \(M_n\to\widehat M_n\) is
injective, since it embeds its free summands by \(R\hookrightarrow\Z_p\)
and preserves its finite \(p\)-primary summands. Left exactness now
gives \(\lim_n M_n=0\).

\smallskip
\noindent\emph{The degree kernel.}
For fixed \(n\ge1\) the images of \(K_j^{\deg}\to K_n^{\deg}\)
stabilize by finiteness. The stable image equals the projection of the
inverse limit. To see this, an element of that image has compatible
finite lifts of arbitrarily large length, by projecting a lift from a
sufficiently high stage. In the product of the finite groups the
closed conditions of compatibility and the prescribed coordinate thus
have the finite intersection property. Compactness gives a full lift.
Since \(\lim_n K_n^{\deg}\) injects into \(\lim_n M_n=0\), every
stable image is zero. This proves pro-vanishing, also at \(n=0\)
by factoring through the first positive stage. The whole tower \(M_n\)
has nonzero images in the degree direction at arbitrarily late stages.

\smallskip
\noindent\emph{First derived limits.}
Use the six-term exact sequence for countable towers and the
Mittag--Leffler criterion \cite[Lemmas 15.88.1--2]{Stacks}.
The finite kernel tower has zero first derived limit. Consequently
\(0\to K_n^{\deg}\to M_n\to I_n\to0\) gives
\(\limone_n M_n\cong\limone_n I_n\). The transition on ideals is
inclusion since the top Euler map is the identity. The nonzero ideals
are cofinal with \(p^jR\) by the cyclic lower bound. Thus
\(\lim_n R/I_n\cong\Z_p\). Applying the same sequence to
\(0\to I_n\to R\to R/I_n\to0\) gives
\begin{equation}\label{eq:limone}
 \limone_n M_n\cong\operatorname{coker}(R\to\Z_p)=\Z_p/R .
\end{equation}

For the completed tower one needs \(\limone_n\pi_0D_n'\), a different
term from the one in the displayed Milnor sequence. The completed
groups are compact Hausdorff and their maps continuous by finite
generation. For any prescribed \(y_n\in\widehat M_n\) the equations
\(x_n-f_{n+1}x_{n+1}=y_n\), with \(f_{n+1}\) the bonding map, can be
solved on every finite segment by working backwards. Compactness gives
a simultaneous solution. The difference map on the product is
surjective, so its cokernel \(\limone_n\widehat M_n\) is zero.
\end{proof}

\begin{remark}[A consequence for nonabelian groups]\label{rem:nonab}
For a finite nonabelian \(p\)-group \(A\) at an odd prime take
\(V_A=\R[A]-1\) and \(M_n(A)=[S^{nV_A},S^0]^A\) with the same
zero-section maps. The published tools \cite{GQ,Iriye,BHZ} imply
\(\limone_n M_n(A)\ne0\). This observation carries no priority claim.
Indeed the rational splitting in \cite[Theorem 2.1]{GQ} makes each
positive-stage top degree ideal nonzero. Choose a normal subgroup of
index \(p\), for example the kernel of a quotient of the nontrivial
abelianization onto \(C_p\). Its geometric fixed points retain the
reduced real regular representation of \(C_p\). By Iriye's formula
\cite[Theorem, p.~159]{Iriye} the degree ideals are cofinal with the
\(p\)-power ideals. Their first derived limit is \(\Z_p/R\) by the
ideal calculation above. The six-term sequence surjects
\(\limone_n M_n(A)\) onto this nonzero group. We make no assertion
here about the ordinary limit or degree growth for such \(A\).
\end{remark}

\section[Comparison with periodicity]{Comparison with the periodicity theorem}
\label{sec:comparison}
We give the deduction of the bounded-error estimate from existing
results. This comparison is logically separate from
Theorems~\ref{thm:bound} and~\ref{thm:limits}. The implication below
uses \cite{BHLM} as stated, including the two inputs listed there as forthcoming.

\subsection{The finite spectrum}
Take \(X_0=F(r)\) of \cite[Theorem 2.2]{Barthel}, a result credited there
to Arone, Dwyer, Lesh and Mahowald. Put \(c(H)=\type(\Phi^H X_0)\). The endpoint types are \(c(1)=r\)
and \(c(G)=0\). The type inequality in \cite[Theorem 1.3]{Barthel}
on \(1\le H\) and \(H\le G\) gives
\[
 r\le c(H)+\rk H,\qquad c(H)\le\rk(G/H).
\]
Thus \(c(H)=\codim H\). Proposition 4.2 and the proof of Theorem 2.2
on p.~17 of the preprint version of \cite{Barthel} identify the top fixed points as
\[
 \Phi^G X_0\simeq
 \sus(\un(1)^D)_+\sm\bigvee_{p^{\binom r2}}S^{1-r}.
\]
The building is a wedge of spheres of dimension \(r-2\), with its
unreduced suspension dualized in this calculation. For \(r=1\) the
suspension of the empty building is \(S^0\). In particular a sphere
\(S^a\), \(a=1-r\), is a retract of \(\Phi^G X_0\).

\subsection{The exponent at height zero}
In \cite[Theorem 1.10 and Example 1.11]{BHLM} use
\(\overline\rho_G=\C[G]-1\). Its underlying real representation is
\(2V\), and \(\dim_\C\overline\rho_G^H=p^{c(H)}-1\).
Put all subgroups in the periodic part \(v\), with the other two parts
empty, and choose \(m(G)=p\) at the unique height-zero subgroup.
Then every \(k_H=1\). For each proper cyclic section \(H/H'\)
the index is \(p\), so \(c(H')=c(H)+1\). The intermediate sum in their
\(\kappa_H(H')\) is empty, giving
\[
 \kappa_H(H')=1,\qquad
 l_H(H')=p^{c(H)+1}-1-\dim_\C\overline\rho_G^{H'}=0 .
\]
This verifies conditions (i)(b) and (ii)(b). The remaining alternatives
are vacuous.

There is therefore a positive integer \(K_0\) and a central self-map
\[
 u:S^{2K_0V}\sm X_0\longrightarrow X_0
\]
whose top map acts on rational homology by a scalar of \(p\)-adic
valuation \(K_0\). For this scalar assertion we use the specific
construction in the proof of \cite[Theorem 9.1]{BHLM}. Its height-zero
entry is \(m(G)^{p-1}=p^{p-1}\) before taking a common power. The same
power multiplies the complex representation exponent \(p-1\) and
the valuation \(p-1\) by the same integer. This choice matters in
passing to the sphere retract.

\subsection{Returning to finite representation spheres}
Let \(\cP\) be the family of proper subgroups. Since \(V^G=0\)
and all proper fixed dimensions are positive,
\(S^{\infty V}=\hocolim_j S^{jV}\simeq\widetilde E\cP\), using the
Euler structure maps. For compact genuine \(A_0,B_0\) one has
\[
 \operatorname*{colim}_j[A_0,S^{jV}\sm B_0]^G
       \cong [\Phi^G A_0,\Phi^G B_0].
\]
Indeed compactness gives the left side as maps into the localization.
Dualize \(A_0\), then take categorical fixed points after smashing
with \(\widetilde E\cP\), and use monoidality of geometric fixed
points. Apply this twice to represent the two retract arrows at some
finite stages \(b_0,c_0\ge0\) by
\[
 S^a\longrightarrow S^{b_0V}\sm X_0,\qquad
 X_0\longrightarrow S^{a+c_0V}.
\]
For \(j\ge1\) use the composite
\[
 S^{a+2jK_0V}\longrightarrow
 S^{b_0V}\sm S^{2jK_0V}\sm X_0
 \xrightarrow{1\sm u^j} S^{b_0V}\sm X_0
 \longrightarrow S^{a+(b_0+c_0)V}.
\]
Its top degree has valuation \(jK_0\) by the rational scalar and the
retract identity. Desuspend the target. For
\(j=\lceil(n+b_0+c_0)/(2K_0)\rceil\) the remaining source has at
least \(n\) copies of \(V\). Precomposition with the remaining zero
sections preserves degree, giving
\begin{equation}\label{eq:old}
 e_n(p,r)\le K_0\ceil{\frac{n+b_0+c_0}{2K_0}} .
\end{equation}
The three parameters are independent of \(n\). Together with the
cyclic lower bound, this proves the claimed implication
\(e_n=n/2+O_{p,r}(1)\) from the cited results. The argument leaves
\(K_0,b_0,c_0\) unspecified. Formula \eqref{eq:bound} instead supplies a
numerical bound for each layer by the direct construction above.

\subsection{Scope of the comparison}
The beginning of \cite[\S2]{BHLM} treats results from R.~Burklund's
\emph{Periodicity in tt-geometry} and \emph{The covering theorem for
\(MU\)} as black boxes, both listed there as forthcoming. We have
not checked those proofs. The inference \eqref{eq:old} is our
specialization of the cited theorems. We do not attribute that displayed
degree formula to either source.

Mitchell's determinant twist and free-module calculation
\cite[\S2 and Theorem 3.1(b)]{Mitchell} precede the algebra in
Section~\ref{sec:free}. In the quadratic case \(m=q/2\) the inverse
twist agrees with the twist, and the shift is
\(2m(1+\cdots+p^{b-1})-b\). Mitchell discusses the untwisted case in remark (3) following that
theorem. Theorem 4.6 and the discussion on p.~240 concern unitary
frames, omission of the trivial summand and a suggestion of Ravenel
to shorten the frames. The unitary input, the top torus and
bottom freeness also have precedents in \cite[\S4]{Barthel}.
The argument here uses the full set of intermediate fixed components,
their Borel modules, one tower for all family extensions and the
dimension comparison \eqref{eq:count}. We make no priority claim
for the individual ingredients or the resulting estimate.

\paragraph{Disclosure of AI assistance.}
OpenAI's ChatGPT assisted substantially with the mathematical arguments,
drafting, source comparisons, verification scripts and typesetting.
The accompanying checks concern specified identities and document
consistency. They provide neither formal verification of the proof
nor external peer review.


\begingroup
\small
\begin{thebibliography}{BHNNNS}
\setlength{\itemsep}{2pt plus 1pt}
\bibitem[BHZ]{BHZ}
W.~Balderrama, Y.~Hou and S.~Zhang.
\href{https://doi.org/10.1112/plms.70201}{\(C_{p^n}\)-equivariant Mahowald invariants}.
\emph{Proc. Lond. Math. Soc.} \textbf{133} (2026), e70201.
\arx{2411.00421v3}.

\bibitem[BS]{BS}
P.~Balmer and B.~Sanders.
The spectrum of the equivariant stable homotopy category of a finite group.
\emph{Invent. Math.} \textbf{208} (2017), 283--326.
\arx{1508.03969}.

\bibitem[BHNNNS]{Barthel}
T.~Barthel, M.~Hausmann, N.~Naumann, T.~Nikolaus, J.~Noel and N.~Stapleton.
The Balmer spectrum of the equivariant homotopy category of a finite abelian group.
\emph{Invent. Math.} \textbf{216} (2019), 215--240.
\arx{1709.04828v3}.

\bibitem[BHLM]{BHLM}
R.~Burklund, M.~Hausmann, I.~Levy and L.~Meier.
Periodicity in \(G\)-spectra.
Preprint, 2 December 2026.
\arx{2612.04707v1}.

\bibitem[GQ]{GQ}
J.~P.~C.~Greenlees and J.~D.~Quigley.
\href{https://doi.org/10.1090/bproc/140}{Ranks of \(RO(G)\)-graded
stable homotopy groups of spheres for finite groups \(G\)}.
\emph{Proc. Amer. Math. Soc. Ser. B} \textbf{10} (2023), 101--113.
\arx{2205.02382v2}.

\bibitem[HHR]{HHR}
M.~A.~Hill, M.~J.~Hopkins and D.~C.~Ravenel.
On the nonexistence of elements of Kervaire invariant one.
\emph{Ann. of Math.} (2) \textbf{184} (2016), 1--262.
\arx{0908.3724}.

\bibitem[HPS]{HPS}
M.~J.~Hopkins, J.~H.~Palmieri and J.~H.~Smith.
Vanishing lines in generalized Adams spectral sequences are generic.
\emph{Geom. Topol.} \textbf{3} (1999), 155--165.
\arx{math/9907198}.

\bibitem[Ill]{Illman}
S.~Illman.
\href{https://doi.org/10.1007/BF01405351}{Smooth equivariant triangulations
of \(G\)-manifolds for \(G\) a finite group}.
\emph{Math. Ann.} \textbf{233} (1978), 199--220.

\bibitem[Iri]{Iriye}
K.~Iriye.
\href{https://doi.org/10.1215/kjm/1250520312}{On images of the fixed-point
homomorphism in the \(\Z/p\)-equivariant stable homotopy groups}.
\emph{J. Math. Kyoto Univ.} \textbf{29} (1989), no.~1, 159--163.

\bibitem[Mil]{Milnor}
J.~Milnor.
\href{https://doi.org/10.2307/1969932}{The Steenrod algebra and its dual}.
\emph{Ann. of Math.} (2) \textbf{67} (1958), 150--171.

\bibitem[Mit]{Mitchell}
S.~A.~Mitchell.
\href{https://doi.org/10.1016/0040-9383(85)90057-6}{Finite complexes with
\(A(n)\)-free cohomology}.
\emph{Topology} \textbf{24} (1985), 227--246.

\bibitem[RV]{RV}
H.~Reich and M.~Varisco.
On the Adams isomorphism for equivariant orthogonal spectra.
\emph{Algebr. Geom. Topol.} \textbf{16} (2016), 1493--1566.
\arx{1404.4034}.

\bibitem[San]{Sankar}
K.~Sankar.
\href{https://doi.org/10.4310/HHA.2020.v22.n2.a13}{Equivariant Steinberg summands}.
\emph{Homology Homotopy Appl.} \textbf{22} (2020), no.~2, 203--220.
\arx{1903.08246v1}.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/07KV}{The Stacks Project,
Tag 07KV}, \emph{\(R\lim\) of abelian groups}.
\end{thebibliography}
\endgroup
\end{document}